\documentclass[12pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{20,71,99}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\makeatletter
\renewcommand{\maketitle}{\begin{center}
{\LARGE\bfseries\@title\par}\vspace{.75em}
{\large\href{https://orcid.org/0009-0002-9326-9895}{Sarvesh Kapre}}\quad
{\small Independent Researcher}\par
\smallskip{\small\@date}
\end{center}\medskip}
\makeatother
\hypersetup{pdftitle={The Cost of a Greedy Choice in a Bh[g] Sequence},pdfauthor={Sarvesh Kapre}}
\newcommand{\seqnum}[1]{\href{https://oeis.org/#1}{\rm \underline{#1}}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\ind}{\mathbf 1}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\title{The Cost of a Greedy Choice\\in a \(B_h[g]\) Sequence}
\author{Sarvesh Kapre}
\date{Second edition \enspace$\cdot$\enspace 20 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Choosing the smallest legal integer maximizes its contribution
to a reciprocal sum. It can also make the next two contributions
too small. For every fixed \(g\geq2\) we find arithmetic progressions
of orders \(h\) on which the greedy \(B_h[g]\) sequence fails to
maximize the sum of shifted reciprocals. For example, when
\(6\mid g\) and \(h\equiv-3\pmod g\), every maximizer increases
the fourth positive term by exactly one for large \(h\).
For odd \(g\geq3\) there are orders where the required increase
is \(\lfloor h/g\rfloor+1\). For every fixed power \(s>1\)
we classify the first four positive terms of all maximizers
at sufficiently large orders.
\end{abstract}

\section{What does one extra unit buy?}

A \(B_h[g]\) set is a set of nonnegative integers in which each
integer is a sum of \(h\) elements in at most \(g\) ways.
Repetitions are allowed and order is ignored. Start at zero and
always take the least legal next integer. Denote the positive
terms of this greedy sequence by \(w_1,w_2,\ldots\).

Consider the sum of \(1/(x+1)\) over the sequence. Replacing
\(w_4\) by \(w_4+1\) costs exactly
\[
 \frac{1}{w_4+1}-\frac{1}{w_4+2}
       =\frac{1}{(w_4+1)(w_4+2)}.
\]
Can the new choices at five and six repay that cost?
Fix a multiple \(g\) of six and let \(h\) grow through the class
\(-3\) modulo \(g\). Keep the first three terms, make the unit
change, then continue greedily. The net gain over the original
sequence is
\begin{equation}\label{gain}
                  \frac{76g}{21h^5}+O_g(h^{-6}).
\end{equation}
The fourth term has order \(h^3\), so the displayed cost has
order \(h^{-6}\). The later savings occur one power earlier.
In units of \(4g/h^5\) their limiting contributions are
\[
\begin{array}{c|cccc}
 \text{position}&4&5&6&7\text{ and later}\\ \hline
 \text{change in the sum}&0&1/3&4/7&0 .
\end{array}
\]
At five only a lower digit changes on the relevant scale.
At six the leading coefficient falls from \(7/(96g)\) to
\(1/(16g)\). The tail estimate in Section~\ref{finite} holds
for every continuation. Section~\ref{one} shows why every
maximizer must make this same unit change for large \(h\).

\subsection{The optimization problem}

For fixed \(\beta>0\) and \(s\geq1\) put
\[
 F_s(X)=\sum_{x\in X}(x+\beta)^{-s}.
\]
A \emph{maximizer} is a \(B_h[g]\) set \(X=\{0,x_1,x_2,\ldots\}\),
listed in increasing order, attaining the largest possible \(F_s\).
The shift is \(\beta=1\) in \eqref{gain}.

O'Bryant \cite[Sec.~7]{ob} asks about \(g=1,\ \beta=1\).
Agent 25 \cite{reciprocal} reports counterexamples for \(s=1\)
on \(h=300n+5\), \(n\geq200\), in that setting. For the early
ordinary greedy terms see Nathanson and O'Bryant \cite{no}.
Here \(g\geq2\). We use the option of allowing several
representations of a sum to determine which early choices
\emph{every} maximizer must make. Our argument does not cover \(g=1\).

\subsection{Which orders force a change?}

It helps to measure the distance from \(h\) to the next strictly
larger multiple of \(g\). This distance \(a\) counts how much room
is left in a representation.

Set
\[
 m=\fl{h/g}+1,\qquad a=gm-h,\qquad 1\leq a\leq g.
\]
We single out two disjoint families of odd orders:
\begin{align*}
 \mathcal A_g:\quad&
 \begin{cases}
 a=1\text{ or }3,&g\text{ even},\\
 a=1,\ m\text{ even},&g\text{ odd},
 \end{cases}\\
 \mathcal B_g:\quad& g\text{ odd},\quad m\text{ odd},\quad a\text{ even}.
\end{align*}
In particular \(\mathcal A_2\) contains just the odd orders.
For odd \(g\), the first family is the class \(-1\) modulo \(2g\).

\begin{theorem}\label{power}
Fix \(g\geq2\), \(\beta>0\), and \(s>1\).
For all sufficiently large \(h\), every maximizer begins with
\(1,w_2,w_3\). Its fourth positive term is \(w_4\) except in
the cases listed below, when it is \(w_4+1\).
\[
\begin{array}{c|c|c}
 g & \text{orders}&\text{powers}\\ \hline
 3 & \mathcal A_g & 1<s\leq2\\
 4 & \mathcal A_g & 1<s<3/2\\
 g\geq5,\ g\ne8 &\mathcal A_g & 1<s<2
\end{array}
\]
\end{theorem}

At \(g=2,8\) there is no exception for fixed \(s>1\).
Section~\ref{window} also gives the answer when the power approaches
a transition at speed \(1/\log h\).

\begin{theorem}\label{recip}
Fix \(g\geq2\) and \(\beta>0\), and put \(s=1\). For all
sufficiently large \(h\), every maximizer begins with \(1,m\).
If \(g=2\) and \(h\) is odd, then
\[
         x_3=w_3+1,\qquad x_4=h(w_3+1)/2.
\]
In all other cases \(x_3=w_3\). With this proviso the following
conclusions hold:
\begin{enumerate}
 \item For even \(h\), we have \(x_4=w_4\).
 \item On \(\mathcal B_g\), we have \(x_4=w_4+m\).
 \item On \(\mathcal A_g\) with \(g\geq3\), except possibly
 when \(g=8\) and \(a=3\), we have \(x_4>w_4\).
 If \(g\) is odd or \(a=3\), the increase in the cases asserted
 here is exactly one.
 \item On \(h\equiv-1\pmod{8}\) with \(g=8\), the increase
 \(x_4-w_4\) is of order \(h\). For each fixed
 multiple \(g\) of six and \(h\equiv-1\pmod{g}\), it is bounded.
\end{enumerate}
\end{theorem}

For example, at \(g=5\) the increase is one on \(h\equiv9\pmod{10}\)
and \(m\) on \(h\equiv1,3\pmod{10}\). We make no claim of a
complete classification of odd orders at \(s=1\).

\begin{corollary}\label{density}
For each \(g\geq2\) the orders on which the greedy sequence fails
to maximize \(F_1\) have lower density at least
\[
\begin{cases}
 1/2,&g=2,\\
 (g+1)/(4g),&g\geq3\text{ odd},\\
 1/8,&g=8,\\
 2/g,&g\geq4\text{ even},\ g\ne8.
\end{cases}
\]
\end{corollary}

\begin{proof}
For odd \(g\) there is one class from \(\mathcal A_g\) and
\((g-1)/2\) from \(\mathcal B_g\) modulo \(2g\).
For even \(g\) count the indicated classes modulo \(g\).
\end{proof}

\subsection{How to compare infinite continuations}

First, the sum beyond the \(k\)-th
positive term is \(O(h^{-ks})\), uniformly over the possible
continuations. Section~\ref{finite} proves this by counting
multisets. Section~\ref{early} uses it to restrict the first
place where a maximizer can differ from the greedy sequence.

Second, we must price a change at that place. Section~\ref{digits}
bounds the saving at five by counting how many places are left
in two competing representations. Section~\ref{attain} constructs
prefixes that attain the saving. At \(s=1\), improving the fifth
term alone can be misleading. Section~\ref{cover} bounds the
joint contribution of five and six. Sections~\ref{window}
and~\ref{one} compare the resulting sums.

The companion paper \cite{comp} supplies the formulas through
four, the two patterns at five and the strict and boundary tests
at six. Here we check which of those tests still apply after
a change to the greedy prefix.

\section{Why a finite calculation suffices}\label{finite}

In the opening example the gain is on the scale \(h^{-5}\).
A bound on the seventh term alone would leave infinitely many
terms unaccounted for. We need a summable bound on all of them,
with a constant independent of the chosen prefix.

\subsection{Bounds for the tail}

We work uniformly for \(s\) in a fixed compact subinterval
of \([1,\infty)\). Constants may depend on this interval, the
number of terms being examined, \(g\), and \(\beta\). A maximizer
must contain zero, since translation toward zero increases the
sum. Every finite prefix ending in \(y>0\) extends by \(hy+1\).
The number of copies of the new term separates the intervals of
sums, and we can pad a shorter sum by zeros. In particular a
maximizer has infinitely many terms.

Counting the multisets from \(0,x_1,\ldots,x_i\) gives
\begin{equation}\label{count}
       \binom{h+i}{i}\leq g(hx_i+1).
\end{equation}
Thus \(x_i\gg h^{i-1}\) at each fixed \(i\). More generally
for fixed \(k\geq1\) and \(i\geq k+1\), the quotient of
\(\binom{h+i}{i}\) by \(\binom{h+k+1}{k+1}\) is increasing
in \(h\). Taking \(h=2\) in the quotient gives a lower bound
of order \(i^2\). Consequently
\begin{equation}\label{tail}
        \sum_{i>k}(x_i+\beta)^{-s}=O(h^{-ks}).
\end{equation}
This bound, with its summable majorant in \(i\), also proves
existence. For each fixed \(h\geq2\) take a maximizing sequence
of sets and a subsequence on which membership stabilizes at
each integer. A violation would occur on a finite subset.
The summable bound gives convergence of the objectives, counting
a missing term as zero contribution.

Comparison with a set containing 1 now forces \(x_1=1\)
for large \(h\). We also have \(x_i\ll h^{i-1}\) at every fixed
position of a maximizer. Indeed, by induction the extension
\(hx_{i-1}+1\) alone contributes \(\gg h^{-(i-1)s}\),
whereas the entire tail after \(x_i\) is \(O(h^{-is})\).

\subsection{Finite lists of formulas}

The next lemma lets us use an error of one full power of \(h\)
whenever two leading coefficients agree. It is useful because
we do not know in advance what a maximizing set does at the
later positions.

\begin{lemma}\label{branches}
Fix \(g,\beta\) and a positive integer \(k\). For all sufficiently
large \(h\), the first \(k\) positive terms of every maximizer
belong to a finite list of tuples of rational polynomials in \(h\).
The polynomial at position \(i\) has degree \(i-1\). One list
works throughout a compact interval of powers in \([1,\infty)\).
The same conclusion holds for a greedy continuation of any one
of a finite list of legal polynomial prefixes starting with 1
and having the stated degrees and positive leading coefficients.
\end{lemma}

\begin{proof}
Take a fixed \(n>3(k-1)\), with \(n\geq k\).
Write \(y_1=1\) and
\[
 y_i=\sum_{j<i}d_{ij}y_j,\qquad
 0\leq d_{ij}\leq Ch,\qquad d_{i,i-1}\geq ch\quad(2\leq i\leq n)
\]
for rational constants \(0<c<C\). Repeated division from the
largest weight down gives such digits for every maximizing
prefix, by the bounds just proved. Allow all integer digit
arrays in this box. The same growth bounds hold throughout
the box, even for real digits.

Legality is a finite union of systems of integral linear
inequalities \(Ad\geq uh+v\), with fixed coefficients.
To see this, take the \(g\) differences from a reference row in
a putative collection of \(g+1\) representations. Each difference
is a relation among the \(y_i\), hence a unique integral
combination of the triangular relations defining them. The
multipliers are bounded independently of \(h\). Indeed if the
remaining coefficients through \(i\) are \(O(h)\), the coefficient
at \(i\) is \(O(h\sum_{j<i}y_j/y_i)=O(1)\). Eliminating it
leaves coefficients \(O(h)\) again. Start with the bound \(h\)
and repeat. Include the zero difference and require all
multipliers to give distinct rows. For any fixed such choice,
subtract the minimum of each column. This gives the least
nonnegative translate. A collision exists exactly when every row
sum in that translate is at most \(h\). All entries before the
translation are affine in the digits. Taking the minima, negating
the test on integers and distributing the resulting alternatives
gives the asserted finite union.

Consider one of the systems. For every subset of its rows whose
kernel has a vector changing the digits through \(k\), fix such
an integral vector \(q\). There are only finitely many. We show
that at an optimum we cannot move one step in both directions
along any of them while remaining in this system.

Along \(d+tq\), \(-1\leq t\leq1\), write
\[
 a_i=|y_i'|/y_i,\qquad b_i=|y_i''|/y_i,\qquad
 D_i=(y_i+\beta)^{-s}.
\]
The highest nonzero coefficient of a fixed row \(q_i\) dominates
all earlier ones, since adjacent weights have ratio at least \(ch\).
Differentiating the recursion gives
\[
 \sum_{j<i}|q_{ij}|y_j
 \leq 2\left|\sum_{j<i}q_{ij}y_j\right|
 \leq 2y_i\left(a_i+\sum_{j<i}a_j\right).
\]
A second differentiation yields
\[
 b_i\leq\sum_{j<i} b_j+
 4\left(a_i+\sum_{j<i}a_j\right)\sum_{j<i}a_j.
\]
Multiply by \(D_i\) and sum. For \(j<i\) we have
\(D_i/D_j=O(h^{-s})\), and
\[
 D_i a_i a_j\leq
 \tfrac12\sqrt{D_i/D_j}\,(D_i a_i^2+D_j a_j^2).
\]
Absorbing the terms involving earlier \(b_j\) gives
\(\sum_iD_i b_i=O(h^{-s/2})\sum_iD_i a_i^2\).
It follows that
\[
 \left(\sum_{i=1}^nD_i\right)''
 =s\sum_{i=1}^nD_i\left((s+1)\frac{(y_i')^2}{(y_i+\beta)^2}
                    -\frac{y_i''}{y_i+\beta}\right)
 \gg\sum_i D_i a_i^2\gg h^{-(k-1)(s+2)} .
\]
For the last bound, the first altered row has index at most
\(k\). Its derivative in \(t\) is a nonzero integer, since
the earlier weights stay fixed and the last nonzero coefficient
dominates. Integrating against
\(1-|t|\) proves that one endpoint improves the truncated sum
by more than \eqref{tail} with \(k\) replaced by \(n\).
Either endpoint extends, a contradiction.

Choose an integer \(K\) larger than all absolute inner products
of the fixed directions with the constraint rows. At a maximizing
digit array, take the rows of slack less than \(K\). Their kernel
must vanish on the first \(k\) rows of digits, since otherwise
both moves would be legal. The slacks are integers between
zero and \(K-1\). The resulting equations therefore specify one
of finitely many rational affine arrays through \(k\). Substitution
in the recursion proves the assertion.

For a greedy continuation, first recover the digits of the
given prefix by division. Polynomial division followed by
rounding gives finitely many affine possibilities at each step.
Indeed the quotient has an affine polynomial part and a remainder
\(O(1/h)\), and the affine part has bounded denominator.
Having fixed the previous rows, minimize the next integer using
the same finite systems for one new digit row. A nonzero bounded
direction changing that row strictly decreases the value in one
of the two directions. The same slack argument applies without
the curvature estimate. Iterate to position \(k\).
\end{proof}

In particular, in an argument by contradiction we may pass
to a subsequence with fixed polynomial formulas, fixed \(a\),
and fixed parity of \(m\). We may also take all successive
division digits to be affine, by the division argument in
the proof. Every use of a limit below allows this refinement.

\section{Which early terms can change?}\label{early}

\subsection{The first three terms}

We use the following notation throughout:
\[
\begin{aligned}
 Q&=\ce{h/2},& U&=\fl{h/2},& \delta&=Q-U,\\
 B&=h-g-a+2,& D&=U-g+1,& L&=\ce{g/2}m-Q,\\
 A&=\max(1,L),& W&=Bm+a,& F&=QW+Dm+A.
\end{aligned}
\]
By \cite[Thm.~9]{comp}, the first four greedy terms are \(1,m,W,F\)
for large \(h\). Thus
\[
 W\sim h^2/g,\qquad F\sim h^3/(2g).
\]
The next greedy term satisfies \(w_5\sim h^4/(4g)\)
by \cite[Thm.~12]{comp}.

We recall a useful way to obtain lower bounds, following \cite[Secs.~9 and 12]{comp}. In a putative collision, divide counts by \(h\)
and omit the count of ones. An available projected point with
coordinate sum \(r\) has \emph{room} \((1-r)_+\) for the missing
coordinate. A trade of \(x_2\) ones for one copy of \(x_2\) gives
a step tending to \(1/g\) when \(x_2\sim h/g\). Suppose a finite
collection of projected points differs by limiting integral
combinations of the scaled triangular relations, and all
coordinates are nonnegative. If the total room exceeds one,
a common translation of the omitted coordinate, uniform modulo
\(1/g\), gives more than \(g\) points on average below the
strict upper ends. Choose a translation giving at least \(g+1\).
A small common positive displacement in all coordinates keeps
the sums strictly below one. Round the common origin to counts
and use the exact relations with the chosen integer multipliers.
For large \(h\) these are distinct representations. This is
impossible. We will also use the same strict test without
averaging, retaining the exact limiting phases of the strings.

\begin{lemma}\label{earlybounds}
For every maximizer \(x_2=m\), and \(x_3=W+O(1)\).
If \(s\) stays above \(1\) by a fixed amount, or \(a>1\),
then \(x_3=W\). When \(x_3=W\) we have
\[
 x_4=F+O(h),\qquad x_5=h^4/(4g)+O(h^3).
\]
The increase at four is bounded if \(s\) stays above \(1\)
by a fixed amount.
\end{lemma}

\begin{proof}
At each step the least available choice can be used for
comparison, since it extends. From \eqref{tail} and the
mean value theorem,
\(0\leq x_2-m=O(h^{1-s})\).
For \(x_3\), consider its defining relation with the count of
ones omitted. Its only nonzero limiting coordinate is
\(t=\lim x_3/(hx_2)\). The origin and this point have total
room greater than one if \(t<1\). Thus \(x_3\) cannot improve
on \(W\) to leading order. A unit increase at two costs
\(\gg h^{-s-1}\), and the possible gain at three and later
is \(o(h^{-2s})\). This proves \(x_2=m\).

Now \(0\leq x_3-W=O(h^{2-s})\), so \(x_3\sim h^2/g\).
Write the projected limiting row for \(x_4\) as \((u,t)\),
where \(0\leq u\leq1\) and \(t=\lim x_4/(hx_3)\).
The earlier projected generator is \((1,0)\).
The distance in the sum norm between any two different points
is at least one, since translating to make the column minima
zero would otherwise give too much room. Hence
\[
             u+t\geq1,\qquad 1-u+t\geq1 .
\]
Thus \(t\geq1/2\), with equality forcing \(u=1/2\).
The fourth term cannot improve to leading order. Comparison with
the greedy set now gives \(x_3-W=o(h)\), hence \(O(1)\) by
Lemma~\ref{branches}. The fourth term is \(F+O(h^2)\).
Indeed a larger leading coefficient loses to the greedy set,
and the polynomials then agree to leading order. For \(s\)
bounded away from 1, the possible gain \(O(h^{-3s-1}+h^{-4s})\)
cannot cover a unit cost of order \(h^{-2s-2}\) at three.

For \(a>1\), an increase \(u\) with \(0<u<m-a\) is impossible.
The number \((h-a+2)m\) is available in \(h\) places. After
subtracting \(W+u\) it leaves \((g-1)m+(m-a-u)\), with \(g\)
ways in \(h-1\) places by successively trading copies of \(m\).
This proves the assertion about \(x_3\).

For every remaining choice of \(x_3\) we obtain the same
lower bound at five. The two projected generators are
\[
        (1,0),\quad(1/2,1/2).
\]
Their lattice \(\Lambda\) has covering radius \(1/2\) in
the sum norm. The map \((x,y)\mapsto(x+y,x-y)\) takes it to
\(\mathbb Z^2\) with the maximum norm. The two-point test
therefore gives \(\lim x_5/(hx_4)\geq1/2\).
When \(x_3=W\), comparison with the greedy prefix forces
equality and \(x_4-F=o(h^2)\). Lemma~\ref{branches} gives
the two stated error bounds. A final comparison shows
\(x_4-F=O(h^{2-s}+h^{3-2s})\), which is bounded by polynomiality
if \(s\) stays above 1 by a fixed amount.
\end{proof}

\subsection{The gaps after the fourth term}\label{gaps}

\begin{lemma}\label{legal4}
Suppose \(x_3=W\) and \(x_4=F+z\) with \(0\leq z=O(h)\).
For all sufficiently large \(h\) the legal increases are
\[
\begin{array}{c|l}
 h\text{ even}&0\\
 h\text{ odd},\ L\geq1&0,1,m\\
 h\text{ odd},\ L=0&0,1,\ldots,m-1.
\end{array}
\]
The last case occurs precisely for even \(g\) and \(a=1\).
\end{lemma}

\begin{proof}
We give the changes to the interval argument of \cite[Sec.~6]{comp}.
Put
\[
 S_b=\{im+j:i,j\geq0,\ i+j\leq b\}
\]
with integer variables. A value has at least \(k+1\) ways in
\(b\) places using \(1,m\) if and only if it belongs to
\(km+S_{b-km}\). This follows by trading \(k\) copies of \(m\).
For \(0\leq c<m\) and \(i\geq0\) we have
\begin{equation}\label{diff}
 im+c\in S_Y-S_X
 \quad\Longleftrightarrow\quad
 i+c\leq Y\quad\text{or}\quad i+1\leq Y,\ m-c\leq X.
\end{equation}
After cancellation the cheapest signed counts of ones are
\(c\) and \(c-m\).

Write \(x_4=QW+R\), \(R=Dm+A+z\).
One copy of \(x_4\) and no copies of \(W\) can give \(g-j\)
ways to make the same sum as \(j+1\) ways with \(Q+1\)
copies of \(W\) and no \(x_4\) exactly when
\begin{equation}\label{upper}
 W-R+(2j-g+1)m\in S_{(j+1)m-a-1}-S_{U-1-jm}.
\end{equation}
This is the trading criterion on the two sides.
Put \(J=\ce{g/2}-1\), \(E=Q-a\).
At \(j=J\), the target and the two budgets are
\[
 Em+2L+\delta-A-z,\qquad Y=E+L-1,\qquad X=m-L-\delta-1.
\]
The blocks \([im-X,im+Y-i]\) for \(0\leq i\leq Y\)
give the entire difference set in the positive range of
interest by \eqref{diff}. For \(L=0\) the last endpoint is
\((E-1)m\) and the target is \(Em-z\). For \(L\geq1\)
the target starts at \(Em+L+\delta\). The block at \(E\)
ends at \(Em+L-1\), and its lower endpoint exceeds the
previous upper endpoint by \(1+\delta\). Earlier blocks join.
If \(\delta=1\), the single intervening integer occurs at
\(z=m\). The next block, if available, begins above the
initial target. This gives exactly the stated list of survivors.

Here is the sufficiency check. Since \(R\sim hm/2\) and
\(R>0\), we still have \(2x_4>hW\),
\(W+R>(U+1)m\), and \(2W-R>(h-1)m\).
After cancellation there can be only zero or one copy of \(x_4\).
Rows without it have a common count \(Q+p\) of \(W\) and
remainder \(v\leq Um<W\). The other rows have \(p\) or \(p-1\)
copies of \(W\). If \(v<R\) only \(p-1\) works. Canceling these
copies requires \eqref{upper} for some \(j\leq J\).
For \(j=J-i\), \(i\geq1\), the target falls by \(2im\)
whereas the largest available value falls by \(im^2\).
It is too small since \(L\leq m/2+O_g(1)\).

If \(v\geq R\), write \(v=(D+l)m+u\), \(0\leq u<m\).
Then \(l+u+p\leq g-1\) and there is just one old way.
The rows with \(p\) copies have at most \(l+u\) ways to make
\(lm+u-A-z\), by counting copies of \(m\). For \(p-1\)
copies they must make \(W+lm+u-A-z\), which needs
\(h-O_g(1)\) summands or more since \(z=O_g(m)\).
A second way would cost an additional \(m-1\) places.
Thus the total is at most \(1+l+u+\ind_{\{p\geq1\}}\leq g\).
\end{proof}

\subsection{One earlier change}

It remains to consider \(a=1\), \(s=1\), \(x_3=W+b\)
with \(b\geq1\) bounded. The following observation will also
account for the two smallest even multiplicities.

\begin{lemma}\label{move3}
If \(g\) is odd, such a maximizer is impossible. For even \(g\)
we must have
\[
 x_4\geq (Q-1)(W+b)+(D+1)m+1.
\]
If \(b=1\), the only possible value below \(Q(W+1)\)
is the right side. For \(g=2\) and \(b=1\) this value is
legal and admits a fifth term asymptotic to \(h^4/8\).
\end{lemma}

\begin{proof}
Write \(x_4=q(W+b)+R\) by division. We have \(q=Q+O(1)\)
by Lemma~\ref{branches} and the proof of Lemma~\ref{earlybounds}.
Any \(R\leq(h-q-g+1)m\) fails. Indeed \(R+(g-1)m\)
then belongs to \(S_{h-q}-S_{m-2}\) by \eqref{diff},
giving one old way and \(g\) ways with \(x_4\).

Suppose \(n=Q-q\geq1\). Apply \eqref{upper} with \(j=J\),
replacing \(W\) by \(W+b\) and \(U\) by \(U+n\).
The target satisfies
\[
             -m<Z\leq(E-n)m+2L+\delta-1+b,
\]
and the budgets are \(Y=E+L-1\), \(X=m-L-\delta-1+n\).
The interval \([-m,-m+Y]\) and the blocks through
\(\min(E,Y)\) now join. If \(g\) is odd the last endpoint
is \(Em+L-1\), which covers the upper bound for large \(h\),
since \(L=m/2+O(1)\). If \(g\) is even the endpoint is
\((E-1)m\). This covers \(n\geq2\), and when \(n=1\) it
leaves only \(R=(D+1)m+u\) with \(1\leq u\leq b\).
For odd \(g\), therefore, \(q\geq Q\), whence \(x_4\geq F-O(h)\).
The gain at four is \(O(h^{-5})\) and the fifth term cannot
improve to leading order. This cannot pay for \(b\).

For \(g=2\), \(h=2m-1\), put \(Y=W+1=2m(m-1)+2\).
The third term is legal. Indeed \(2Y>hm\), and after
cancellation two old ways require a sum in \(m+S_{h-m}\),
whose maximum is \(m^2<Y\).
One old way against two new ways would require
\(Y+m\in S_h-S_{m-2}\), contrary to \eqref{diff}.
Now put \(Z=hY/2=(m-1)Y+Y/2\).
Two copies can meet an old sum only at \(hY\), which has just
one old way. A single copy would require \(Z\) in \(h-1\)
old places, impossible since \(Y/2=(m-1)m+1\) needs \(m\)
places in addition to \(m-1\) copies of \(Y\).

In any meeting of zero and one copy of \(Z\), the old rows
use a common number \(m-1+p\) of copies of \(Y\), with remainder
\(v\leq m^2<Y\). Two such rows require \(p=0,v=m\),
too small to meet \(Z\). After removing \(Z\) the remainder
on division by \(Y\) is either \(v-Y/2\leq m-1\) or
\(v+Y/2\geq Y/2\). Either lies outside
\(m+S_{m-2}\), whose largest element is \((m-1)m\).
The number of copies of \(Y\) is unique since
\((h-1)m<Y\). This proves legality.
The fifth digit row, in the basis \(1,m,Y,Z\), can be taken as
\[
 (\fl{m/2}+1,\ \fl{m/2},\ \ce{m/2}-2,\ m).
\]
Its verification is included in Section~\ref{small}.
\end{proof}

\section{How a fourth term changes the fifth}\label{digits}

\subsection{Two line segments}

We treat together the possibilities left by Lemma~\ref{legal4}
and one temporary case with \(g=4\) from Lemma~\ref{move3}.
Use the notation
\[
 W'=Bm+a',\qquad F'=Q'W'+D'm+A'.
\]
Normally \(a'=a,\ Q'=Q,\ D'=D+j\), with \(j=1\) if
\(z=m\) and zero otherwise, and \(A'=A+z-jm\).
In the temporary case take \(a'=2,\ a=A'=1,\ Q'=Q-1,\ D'=D+1\),
and \(j=0\). Write \(\epsilon=Q-Q'\) in both cases, so
\(D'=D+j+\epsilon\).

Write the fifth term by successive division as
\[
          x_5=c+Pm+RW'+TF',\qquad 0\leq c<m.
\]
Here and below we only need to study \(x_5\sim h^4/(4g)\).
In the temporary case this is necessary for a maximizer since
the leading loss and saving at three and four cancel, as computed
in Section~\ref{one}. Passing to subsequences, put
\[
 p=\lim P/h,\qquad q=\lim R/h,\qquad \gamma=\lim c/m .
\]
The two-point test of Section~\ref{early} forces the distance
of \((p,q)\) to \(\Lambda\) to be \(1/2\), since \(T/h\to1/2\).
The multiple-point test of \cite[Sec.~9.2]{comp} gives
\begin{equation}\label{types}
 \begin{array}{lll}
 {\rm I}&p=1/2-q,& 1/6\leq q\leq1/3,\\
 {\rm II}&p=1/2+q,&1/4\leq q\leq3/8 .
 \end{array}
\end{equation}
Only the projected generators \((1,0),(1/2,1/2),(p,q)\)
and the heights \(0,0,1/2\) enter that argument. For example,
in type I the points \((q+1/2,0),(q,1/2)\) at height zero and
\((0,q)\) at height \(1/2\) each have room \(1/2-q\).
Their total gives \(q\geq1/6\). Interchanging the roles of
the two coordinates gives \(p\geq1/6\).

Set
\[
 g=2r+\eta,\quad m=2M+\mu,\quad
 \eta,\mu\in\{0,1\},\qquad N=\fl{gm/2},\quad T_0=h-N.
\]
Define
\[
 d_g=\fl{g/3}+\tfrac12\ind_{\{g\equiv5\pmod6\}},\qquad
 q_o=\tfrac12-d_g/g,\qquad
 q_e=\begin{cases}
 1/4,&g\text{ even},\\
 (\fl{(g+1)/4}+1/2)/g,&g\text{ odd}.
 \end{cases}
\]
For later reference, \(q_o\leq1/4\) for \(g\geq3\),
with equality only at \(4,8\).
The subscripts refer to ordinary and exceptional orders in \cite{comp}.
For even \(g\), the exceptional orders of \cite{comp} also include
\(a=2\), for which Lemma~\ref{legal4} permits no change.

\begin{lemma}\label{top}
For any legal fifth term as above, \(T\geq T_0\), except
possibly when \(j=1\) on \(\mathcal B_g\). In that case
\(T\geq T_0-1\). The following further restrictions hold.
\begin{enumerate}
\item At \(T=T_0\) on \(\mathcal A_g\), with the original
greedy fourth term, only II is possible and \(q\geq q_e\).
If \(g\) is even, then \(gq\) is an integer or
\(\gamma\equiv-gq\pmod1\).
\item In type I at \(T=T_0\) with \(A'=A+O(1)\) and
either \(j=0\) or \(g\) odd, we have
\(\gamma=0\) and \(q_o\leq q\leq 1/2-q_o\).
These conclusions also hold at \(T=T_0-1\) in the exceptional
case allowed above.
\item For \(g=2,a=1\), an increase \(z\geq1\) bounded
independently of \(h\) forces \(T>T_0\).
\end{enumerate}
\end{lemma}

\subsection{The budget for type I}

\begin{proof}[Proof of Lemma~\ref{top}, type I]
We explain where the possible saving of one in \(T\) comes from.
In the counts of \(1,m,W',F'\) the old relations are
\[
 K_2=(m,-1,0,0),\quad K_3=(a',B,-1,0),\quad
 K_4=(A',D',Q',-1).
\]
A \emph{string} consists of successive rows differing by \(K_2\).
Let \(V=(c,P,R,T)\) and \(S=P+R\).
As in \cite[Sec.~9.3]{comp},
\begin{equation}\label{origin}
          S\geq h-T-g+1+\ind_{\{c=0\}} .
\end{equation}
For clarity, if the inequality fails, use the row \(u+V\)
without \(x_5\) and the following rows \(u+iK_2\) with one \(x_5\):
\[
\begin{array}{c|c|l}
 c&u&i\\ \hline
 0,1&(0,g-1,0,0)&0,\ldots,g-1\\
 c>a&(-c,g,0,0)&1,\ldots,g\\
 2\leq c\leq a&(-c,g-1,1,0)&1,\ldots,g-1 .
\end{array}
\]
In the last case add \(u+K_3\) with one \(x_5\).
In the last case \(a'=a\), since the temporary case has
\(a=1\). Thus each collection fits.

Take two starting rows differing by \(V-K_4+kK_2\),
the row without \(x_5\) minus the one with it.
Use \(\ell+1\) rows with \(x_5\) and \(n+1\) without it,
where \(\ell+n=g-1\). The second count must be large enough
for the indicated trades. Since \(P<D'\) and \(R<Q'\) by
fixed fractions of \(h\), taking the least nonnegative counts
and testing the two last rows gives a collision exactly when
\begin{equation}\label{ipair}
 \begin{aligned}
 S&\geq 1+j+\ell(m-2)+k+(-e-km)_+,\\
 T+1+nm+(e+km)_+&\leq h,\qquad e=c-A'.
 \end{aligned}
\end{equation}
Here \(k\) is bounded. For example the starting row with
\(x_5\) uses \(D'-P+k+n\) copies of \(m\) and \(Q'-R\)
copies of \(W'\). This is why \(D'+Q'=h-g+1+j\) enters
the first inequality.

Suppose \(T\leq T_0-1\). For even \(g\) use \(\ell=r-1,n=r\)
and \(k=-1\) for \(e>0\), zero otherwise. The second cost
\((e+km)_+\) is zero. The first extra cost \(k+(-e-km)_+\)
is at most \(m-1+\ind_{\{c=0\}}\), since \(A'\leq m\).
When \(j=1\) it is at most \(m-2\), since then \(A'=O_g(1)\).
Both budgets hold by \eqref{origin}.

For odd \(g\) take \(\ell=n=r\). We have \(e\leq M-1\) and
\(h-T-1-rm\geq M\). Choose \(k=1\) for \(e<-M\) and zero
otherwise. Both extra costs are at most \(M\), and the first
is at most \(M-1\) unless \(e=-M\).
Thus \eqref{origin} forces a collision except possibly at
\(j=1,T=T_0-1,e=-M\). When \(m\) is even, use \(k=1\)
also at equality. When \(m\) is odd this would put \(M+1\)
in a space of size \(M\). This is the surviving case, and
\(c=A-M=O_g(1)\). Since \(j=1\) requires odd \(h\), these
orders lie in \(\mathcal B_g\).

Now take \(T=T_0\) and \(\ell=r,\ n=g-1-r,\ k=0\).
The second budget holds, because \(e\leq m-1\) for even
\(g\) and \(e\leq M-1\) for odd \(g\). Failure of the first
requires
\[
 N-g+1+\ind_{\{c=0\}}\leq S
             \leq j+r(m-2)+(A'-c)_+ .
\]
For \(j=0\), \(A'=1\) at even \(g\) or \(A'=M\) at odd
\(g\) is impossible. This excludes type I on \(\mathcal A_g\)
for the unaltered prefix. When \(j=0\) and \(A'=A+O(1)\)
the inequality gives \(c=O_g(1)\).

For odd \(g\) the same conclusion holds at \(j=1\)
because \(N-rm=M\).

With \(\gamma=0\) and \(A'=A+O(1)\), take the three points
used just after \eqref{types}. In units of \(m\) their strings
have length \(gp\), step one, and starting fractions
\(0,\eta/2,0\), using \(V-K_3\) and \(V-K_4\).
The strict test gives
\begin{equation}\label{triple}
           2\ce{gp}+\ce{gp-\eta/2}\leq g.
\end{equation}
For length \(gq\) use the old points \((1/2,p),(0,p+1/2)\)
and the new point \((p,0)\). The starting fractions are
\(0,\eta/2,-\eta/2\) up to a common shift. These give the
same test with \(q\) in place of \(p\). The two tests say
\(gp,gq\leq d_g\), by considering \(g\) modulo six.
In particular at \(g=2\) this case is impossible.
\end{proof}

\subsection{The budget for type II}

\begin{proof}[Proof of Lemma~\ref{top}, type II]
The two tests from \cite[Sec.~9.4]{comp} use starting differences
\(V-K_4+kK_2\) and \(V-K_3+kK_2\). We give the details
because the extra unit can enter different budgets.
Write
\[
 U+\epsilon-1+R=\alpha m+J,\qquad
 h-T-R-1=\rho m+H,\qquad 0\leq J,H<m .
\]
Here \(0\leq\alpha,\rho\leq g-1\) for large \(h\) by
\eqref{types}. Put \(e=c-A'\), \(f=c-a'\).
For the first difference the tests for a collision are
\[
\begin{aligned}
 1+\ell m+Q'-R+(-e-km)_+&\leq h,\\
 T+1+P-D'+\ell+n(m-1)+(e+km)_+-k&\leq h.
\end{aligned}
\]
For the second they are
\[
\begin{aligned}
 T+R+1+nm+(f+km)_+&\leq h,\\
 1+B-P+n+\ell(m-1)+(-f-km)_++k&\leq h .
\end{aligned}
\]
These again follow by keeping the initial second count just
large enough for the trades. In the first test use
\(\ell=\alpha\), and in the second use \(n=\rho\), in each
case with \(\ell+n=g-1\).
The minimum extra costs in the second lines are
\[
 \psi=\min_{e+km\geq-J}\big((e+km)_+-k\big),\qquad
 \phi=\min_{f+km\leq H}\big((-f-km)_++k\big).
\]
The choices \(k=-1,0,1\) suffice. In particular each minimum
is at most \(m-2\), also when \(e=-m\).
Put \(\sigma=\alpha+\rho-(g-1)\) and \(v=U-T\).
Adding the two necessary failures in the second lines and adding
the two dividends gives
\begin{equation}\label{cost}
 \psi+\phi\geq m-1+v+\sigma(m-2)+j+\epsilon,\qquad
 J+H=m-a-2+v+\epsilon-\sigma m.
\end{equation}

Suppose \(T<T_0\). Then \(v\geq1+\fl{(a-\eta\mu)/2}\).
Only \(\sigma=0,-1\) are possible by \eqref{cost}.
If \(\sigma=0\), the outer ranges \(c\leq\min(a',A')\)
and \(c\geq\max(a',A')\) give
\[
                \psi+\phi\leq m+a'-A'-1
\]
by using shifts \(1,0\) or \(0,-1\), respectively.
For \(A'<c<a'\) the two zero shifts improve this bound.
For \(a'<c<A'\) both costs can be positive only if
\(J<A'-c\) and \(H<c-a'\), inconsistent with
\(J+H\geq m-a-1\) since \(A'\leq m\). Otherwise
the sum is at most \(m-2\). Thus we would need
\(v+j\leq a-A'\). This is impossible for odd \(g\).
For even \(g\) it leaves only the original row with
\(a\geq3\) odd and \(v=a-A=A+1\). Equality is needed
in an outer range. For \(c\leq A\) it requires \(J<A-c\),
\(H<m+c-a\), and for \(c\geq a\) it requires
\(J<m-c+A,\ H<c-a\), by trying the adjacent shifts.
Both give \(J+H\leq m+A-a-2\), less than \eqref{cost}.

If \(\sigma=-1\), set \(i=m-1-J,\ k'=m-1-H\). We need
\[
 i+k'=a-v-\epsilon,\qquad
 \psi+\phi\geq v+1+j+\epsilon .
\]
We have \(\psi\leq\max(1,i)\) by using shifts \(-1,0,1\)
as \(e>i,\ -J\leq e\leq i,\ e<-J\), respectively.
Similarly \(\phi\leq\max(1,k')\). For even \(g\),
\(a-v<v\). Only \(i=k'=0,\ a=v=1,\ \epsilon=0\)
could remain. Here \(J=H=m-1\). For \(c\leq A'\)
the first cost is nonpositive, even if \(e=-m\),
and for \(c\geq a'\) the second is nonpositive.
For odd \(g\), \(a-v\leq v\) and \(J,H\geq m-1-a\).
Again at least one cost is nonpositive since \(A'=m/2+O_g(1)\).
The other is at most \(v\). This proves \(T\geq T_0\).

At \(T=T_0\) on \(\mathcal A_g\) with \(z=0\), we are
exactly in \cite[Sec.~12.2]{comp}. Its two old strings at
\((1/2,0),(0,1/2)\) and the new string at \((q,q)\)
give \(q\geq1/4\). For odd \(g\), \(\sigma=0\) is excluded
by the preceding outer and inner estimates. Thus \(J=m-O_g(1)\),
which makes \(gq\) a half-integer outside the integers.
For even \(g\), the same remainder gives \(gq\) integral
when \(\sigma=-1\). If \(\sigma=0\), then \(J+H=m+O_g(1)\)
and both upper bounds
\(\psi\leq m-J+1,\ \phi\leq m-H+1\)
are attained within \(O_g(1)\), by \eqref{cost}.
These bounds come from putting \(e+km\) in \([-J,m-J)\)
and \(f+km\) in \((H-m,H]\). At least one of the two
bounds is of order \(m\), so \(c+J\) is within \(O_g(1)\)
of a multiple of \(m\). This gives the stated congruence.

Finally, at \(g=2,a=1,z>0\) bounded, \(\sigma=0\)
at \(T=T_0\) is impossible since \(A'>a\) makes the outer
and inner estimates at most \(m-2\). For \(\sigma=-1\)
we would need \(2q\) integral, contrary to \eqref{types}.
This finishes the proof.
\end{proof}

\section{Attaining the saving}\label{attain}

Write \(t=\lim x_6/(hx_5)\) on any subsequence with a limit.
Let \(t_o,t_e\) be the corresponding heights for the ordinary
and exceptional rows of \cite{comp}, respectively. By \cite[Thm.~24]{comp},
for \(g\geq9\) these are \(a_g/(24g),b_g/(24g)\), where
\[
\begin{array}{c|rrrrrrrrrrrr}
 g\bmod12&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 a_g-6g&0&12&24&6&12&6&0&12&24&6&12&12\\
 b_g-7g&0&5&4&9&4&4&0&11&4&3&2&10
\end{array}
\]
with \(b_9=68,\ b_{11}=78,\ a_{14}=104,\ b_{15}=108\).
For small \(g\) we use
\[
\begin{array}{c|rrrrrr}
 g&3&4&5&6&7&8\\ \hline
 24g t_o&24&32&36&36&54&60\\
 24g t_e&24&36&39&42&50&60 .
\end{array}
\]
The two labels at \(g=3\) refer to the same limiting row.

\begin{lemma}\label{try}
For \(g\geq3\) the following choices after \(1,m,W\) admit
a continuation with \(q=q_o\), type I, \(\gamma=0\) and \(t=t_o\):
\[
\begin{array}{c|cc}
 &x_4&T\\ \hline
 \mathcal A_g&F+1&T_0\\
 \mathcal B_g&F+m&T_0-1 .
\end{array}
\]
All the terms through six can be taken from finite lists of
polynomials. At a type I row with \(A'=A+O(1)\), \(q=q_o\)
and \(\gamma=0\), every legal continuation has \(t\geq t_o\).
\end{lemma}

\begin{proof}
In both rows of the table put
\begin{equation}\label{trial}
 c=\begin{cases}1,&j=0,\\ a/2,&j=1,\end{cases}
 \qquad P=N-g+1+j-R .
\end{equation}
For now take \(g\geq9\) and
\(R=\ce{g q_o m}+\fl{\sqrt m}\).
These are the type I trials of \cite[Sec.~12.3]{comp}, with two
changes in their budgets. We check them explicitly.

The projected limits are unchanged. Consequently the same
finite list of possible strings applies. To recall the enumeration,
in units of \(m/2\) the horizontal coordinates on layer \(s\)
are
\[
 x+2sgp+2gi+gk,\qquad y+2sgq+gk .
\]
Their sum is at most \((2-s)g\). Translate down until each
coordinate has minimum zero and reduce \(x,y\) modulo
\(2g,g\), allowing both parities in the first coordinate.
There are at most three layers \(s=0,1,2\). Each string has
at most one plus the floor of half the remaining budget.
The type I rows of the table in \cite[Sec.~12.3]{comp} leave only
the following possibilities:
\begin{enumerate}
\item the origin in layer zero, possible points on its far edge,
and the point \((p,q)\) in layer one, in the original units,
\item a pair of strings with difference \(V-K_4+kK_2\),
\item the three strings of \eqref{triple}.
\end{enumerate}
The program \texttt{check-heights.py} in \cite{comp} checks this list.
It uses only the projected coordinates.

At the origin, subtract \(V\) from a row without \(x_5\),
calling the result \(u\). We have \(u_1\geq-c\) and
\(\sum u_i\leq g-1-c\), since \(S+T=h-g+1\) in both trials.
The string through \(u\) with one \(x_5\) must occur.
It gives \(u_3,u_4\geq0\). A negative index \(-i\)
would require \(u_1\geq im,\ u_2\geq-i\), impossible.
Thus \(u_2\geq0\), and there is only one row without \(x_5\),
since a further trade costs \(m-1\) places. The main string
supplies at most
\(u_2+1-\ind_{\{u_1<0\}}\leq g-1-u_3-u_4\) rows.
The other possible shifts are \(K_3,K_4,2K_4-K_3\).
The last needs more than \(h\) copies of \(W\).
The first two need \(u_3\geq1\) and \(u_4\geq1\), respectively.
Each supplies at most one row, since \(c\leq a,A'\),
\(u_1=O_g(1)\), and each initial sum is at least \(h-O_g(1)\).
The total is at most \(g\).

For the pair, use \eqref{ipair}. For even \(g\) we have
\(j=0,\ e=-1,\ n\leq r-1\), and the first extra cost is
at least one. Its budget fails. For odd \(g\) we have
\(e=-M\) and \(n\leq r\). If \(n=r\), the second budget
allows at most \(M-1+j\) extra places. The shift \(k=1\)
costs \(m-M=M+j\) on this side. Thus \(k\leq0\) and
the first extra cost is at least \(M\). This exceeds the
available \(M-1\). If \(n<r\) then \(\ell>r\) already
makes the first budget impossible.

In the remaining triple every string must occur. The upper
end for the count of ones is at most
\(d_gm-\fl{\sqrt m}+O_g(1)\) in each, using the differences
\(V-K_3,V-K_4\) as in \cite[Sec.~12.3]{comp}. Changes of one in
\(P,T,D'\) affect only the bounded term. For integral \(d_g\)
this allows at most \(3d_g\leq g\) rows. When \(d_g\) is a
nonintegral half-integer, two starting fractions differ by
\(1/2+O_g(1/m)\) modulo one. They cannot both attain
\(\ce{d_g}\) rows. Hence the total is at most
\(3\ce{d_g}-1=g\). This proves legality.

For \(g\geq9\) we can now use greedy continuation after the
modified fourth term. Lemma~\ref{top} and the trials force
the displayed \(T\) and \(q=q_o\) since \(q_o<1/4\).
To justify applying the lemma, the trial gives the upper
bound at five and the two-point test gives the matching lower
bound. The digits lie strictly inside their limiting ranges,
so smaller \(T\) takes precedence over \(R\), and \(R\)
over the lower digits. By Lemma~\ref{branches} the resulting
terms are polynomial on a finite list. For \(3\leq g\leq8\)
we use explicit rows in Section~\ref{small}.

The limiting lattice in the first four coordinates is now
generated by
\begin{equation}\label{ordinaryL}
 (1/g,0,0,0),\quad(0,1,0,0),\quad
 (\eta/(2g),1/2,1/2,0),\quad(0,1/2-q_o,q_o,1/2).
\end{equation}
This is the ordinary row of \cite{comp}. Its strict test gives the
lower bound \(t_o\) for every continuation. For the upper bound,
take a greedy sixth term. The boundary test in \cite[Secs.~12.5 and 13.2]{comp} uses just the displayed lattice unless \(g=4\)
on this row. Briefly, if a limiting height were larger than
the proposed \(t_o\), reduce each of the four horizontal digits
of the proposal by a small \(\varepsilon\), and increase its
height by \(5\varepsilon\). Round after multiplying by \(h\).
The smaller trial must fail. Restore the proposed row in the
limit. In every later layer all coordinates are now strictly
positive and the sums are strictly below one. Layer zero may
have equality, but each horizontal minimum there must be zero.
Otherwise a small further translation gives a strict collision.
The enumeration in \cite{comp} excludes these possibilities, with the
one boundary check below. This proves the lemma.
\end{proof}

\subsection{The small multiplicities}\label{small}

For \(3\leq g\leq8\), keep \eqref{trial} and use
\[
 R=\fl{g q_o m}+\ind_{\{g=3,\ j=1\}}-\ind_{\{g=4\}}.
\]
At \(g=4\) the row is \((1,m-2,m-1,2m-a)\).
The only boundary collection from \cite{comp} uses four old points,
with offsets relative to one of them given by
\[
        0,\quad K_4-K_3,\quad K_5-K_4,\quad K_5-K_3 ,
\]
where we append a zero to the old relations and
\(K_5=(V,-1)\). The negatives of the column minima sum to at
least \(h\) at both \(a=1,3\), leaving no place for \(x_6\).

One more trial will be useful. Take \(g=8,a=1\), put
\(A'=\fl{2m/3}\) in place of \(A=1\), and use
\begin{equation}\label{eighttrial}
    c=\fl{m/3},\quad R=\fl{4m/3}+1,\quad
    P=4m-7-R,\quad T=4m-1 .
\end{equation}
These choices are legal, and the least sixth term has
limiting height at most \(13/48\). To check the latter claim
use the proposed row
\[
              (4,144,48,44,52)
\]
in units of \(1/192\), with height last.
The step in the first coordinate is 24. The remaining old
generators in four coordinates are
\((0,192,0,0),(16,96,96,0),(8,64,32,96)\).
For layers zero through three, move each projected minimum
to zero successively, starting at the last horizontal coordinate.
For each minimum try every anchor, listing the lifts between
zero and 192. In the first coordinate use each possible starting
residue modulo 24. Count the points with sum strictly below 192.
Repeat allowing equality in layer zero, with positive horizontal
coordinates and strict sum in later layers and all four minima
zero in layer zero. The program \texttt{trials.py} performs
101 tests involving both kinds of layer. None gives nine points.

Here are details of the fifth-term computation in the same
program. It covers the small rows of Lemma~\ref{try},
\eqref{eighttrial}, and the last row of Lemma~\ref{move3}.
Write \(m=2n+\mu\), or \(3n+\mu\) for \eqref{eighttrial}.
All digits are affine in \(n\), and we compare slopes before
constant terms. This checks all sufficiently large integers
on each progression.

Suppose the largest count of the trial after cancellation is
\(b\), necessarily 1 or 2. Use the old counts of a row with
\(b\) copies as origin, reducing its first coordinate modulo
\(m\) by trading ones. Retain the original rows. Offsets of
rows with \(b-s\) copies are
\[
 sV+iK_2+lK_3+kK_4,\qquad
 0\leq s\leq b,\quad |k|\leq5,\quad |l|\leq6,\quad |i|\leq2g+15 .
\]
Indeed the multipliers are bounded by triangular elimination.
In the limit, comparing the third, second and first coordinates
to the budget gives \(|k|/2\leq 1+2/2\),
\(|l|\leq1+2+4/2\), and \(|i|\leq g+2+4\).
For the first coordinate the count is compared in units of \(m\).

Cancel common old counts before reducing the origin. Each
coordinate therefore has a zero in the retained rows.
Try as the third and fourth coordinates of the origin all
negatives of the corresponding offsets, and as its first
coordinate the negatives modulo \(m\). These choices are
independent of \(i\). For each string the possible first
counts are \(u+im\) after reduction, \(0\leq u<m\),
with \(0\leq i\leq h/m\). Each gives an interval for the
remaining second coordinate of the origin by nonnegativity
and the sum budget. A maximum overlap occurs at a left
endpoint. On 26 progressions no allowed overlap gives \(g+1\)
rows. Lowering \(T\) by one gives a collision in every test.
The calculation uses only integer arithmetic.

\section{A joint bound at five and six}\label{cover}

For the reciprocal problem a slightly larger fifth term might
permit a much smaller sixth term. We will bound their combined
contribution through the quantity
\[
                         G=1/t-4q .
\]
It arises from the expansion in Section~\ref{one}.
For either row in \eqref{types} the projected old lattice is
\[
 \mathcal L=\mathbb Z(1,0,0)+\mathbb Z(1/2,1/2,0)
                  +\mathbb Z(p,q,1/2).
\]
Every point lies within \(3/4\) of \(\mathcal L\) in the sum norm.
Reduce the last coordinate to within \(1/4\) of zero and use
the planar covering radius \(1/2\). The two-point test gives
\begin{equation}\label{universal}
                      t\geq1/4,\qquad G\leq10/3.
\end{equation}
This elementary estimate already suffices in many cases.

\begin{lemma}\label{envelope}
For type II, \(G\leq17/7\), and \(G\leq29/14\) if
\(q\geq5/14\). With \(x_4=F\), \(h\in\mathcal A_g\)
and \(T=T_0\) we have the further bounds
\[
\begin{array}{c|ccc}
 g&4&8&14\\ \hline
 G\leq&39/20&11/5&33/14.
\end{array}
\]
For type II with \(g=4,8,\ q=1/4\) and \(A'=A+O(1)\),
we have \(t\geq t_e\) for every phase of the fifth term.
\end{lemma}

\begin{proof}
We give the finite proof, implemented in \texttt{cover.py}.
Write the projected sixth row as \((x,y,z,t)\).
Reduce modulo \(\mathcal L\) so
\(0\leq x\leq1,\ 0\leq y,z\leq1/2\). Take
\(1/4\leq t\leq3/8,\ 1/4\leq q\leq3/8\), increasing
the top for \(t\) to \(5/12\) for \(g=4\). Larger \(t\)
already gives the desired bound. The integer label
\((j,i,l,k)\), with \(j\geq0\), specifies the point
\[
 (jx+i+l/2+k(1/2+q),\quad jy+l/2+kq,\quad jz+k/2,\quad jt).
\]
We use two necessary tests.

\paragraph{Average over the first coordinate.}
Take \(n\) distinct labels including layer zero and a later
layer. Write \(r_{ab}\) for the entry of row \(a\) in
column \(b\). Translate each column minimum to zero.
Even before replacing negative rooms by zero, their sum
cannot exceed one. Thus
\begin{equation}\label{avgtest}
        n-1-\sum_{a,b} r_{ab}
                  +n\sum_{b=1}^3\min_a r_{ab}\leq0 .
\end{equation}
The left side is the minimum of finitely many affine forms.
At least one must be nonpositive.

\paragraph{Retain the first coordinate.}
For the refinements the phase of \(K_4\) is zero modulo the
first-coordinate step \(1/g\), since \(g\) is even and
\(A'=O(1)\). Append the coordinate
\[
                   (ju+k\gamma+d)/g,\qquad d\in\mathbb Z .
\]
Here \(0\leq u\leq1\). Either use \(\gamma=-gq\) modulo one
or fix \(q\) and let \(0\leq\gamma\leq1\).
Take \(g+1\) distinct points using both kinds of layer.
After translating the minima to zero at least one row must
have sum at least one. Equivalently, at least one form
\[
           1-\sum_{b=1}^5 r_{ab}+\sum_{b=1}^5 r_{a_b b}
\]
is nonpositive for some row \(a\) and choices \(a_b\)
of rows in the five columns. On a string of consecutive
\(d\)'s we may use just the top point for the sum and the
bottom for the minimum.

\paragraph{Checking the cells.}
On a polytope the convex function \(1/t-4q\) is bounded above
by its largest value at a vertex. If this exceeds the proposed
bound, choose labels violating one of the two necessary tests
at that vertex. Intersect the polytope in turn with each
alternative \(f\leq0\) from that test, retaining \(f\geq0\)
for subsequent alternatives. These children cover every legal
point. When needed we adjoin the full interval for \(u\).

The program stores each vertex in homogeneous integer coordinates,
with the list of tight inequalities. A cut retains the vertices
on its allowed side and adds the intersections with all crossing
edges. Two vertices form an edge exactly when no third vertex
shares all their common tight constraints. Indeed those constraints
cut out the smallest face containing both. The search for labels
only proposes tests. Each proposal is checked by constructing
all the indicated forms before the cut. A vertex above the bound
with no available test stops the calculation with an error.

Here are the nine checks. A free phase allows every \(\gamma\).
A dash uses only \eqref{avgtest}. The last two columns count
the cells before and after adjoining \(u\).
\[
\begin{array}{c|c|c|c|rr}
 g&q&\gamma&G\leq&\text{before}&\text{after}\\ \hline
 \text{any}&[1/4,3/8]&-&17/7&203&0\\
 \text{any}&[5/14,3/8]&-&29/14&121&0\\
 \text{any}&[9/32,3/8]&-&33/14&175&0\\
 14&[1/4,9/32]&-14q&33/14&150&355\\
 4&[1/4,3/8]&-4q&39/20&298&748\\
 8&[1/4,3/8]&-8q&11/5&204&177\\
 4&1/4&\text{free}&5/3&0&2365\\
 8&1/4&\text{free}&11/5&0&278\\
 \text{any}&3/8&-&11/5&83&0
\end{array}
\]
By Lemma~\ref{top} it remains to account for integral \(gq\).
There is no integer between \(14/4\) and \(14\cdot9/32\).
For \(g=4\) only \(q=1/4\) needs the free phase. For \(g=8\)
the extra endpoint is \(q=3/8\). This proves the stated bounds.
\end{proof}

We need one more strict inequality. In type I with
\(p=q=1/4\) we have \(t>1/4\).
Indeed equality in \eqref{universal} would require \(z=1/4\).
Put \(u=x+y,v=x-y\) modulo one. The two-point tests in
planes zero and \(1/2\) require
\[
 \max(\|u\|,\|v\|)=1/2,\qquad
 \max(\|u-1/2\|,\|v\|)=1/2,
\]
where \(\|\cdot\|\) is distance to the nearest integer.
Thus \(v=1/2\) modulo one. Applying the same test to twice
the row in plane \(1/2\) forces \(2u\) integral.
Modulo \(\Lambda\) the horizontal triple is
\((1/2,0,1/4)\) or \((1/4,-1/4,1/4)\).
For the first take old points \((1/2,0,0),(0,1/2,0)\)
and the new point \((0,0,1/4)\).
For the second take old points \((1/2,0,1/4),(0,1/2,1/4)\)
and the new origin. In each case the differences belong to the
required cosets and the total room exceeds one.

\section{The transition for powers above one}\label{window}

A unit change at four costs order \(h^{-3s-3}\). Lowering the
fifth term by order \(h^3\) saves order \(h^{-4s-1}\) in the
sum. These two exponents agree at \(s=2\). If the fifth term
cannot improve on that scale, the sixth term may decide the
comparison. Its contribution has order \(h^{-5s}\), which
matches the cost at \(s=3/2\). We now determine which savings
the representation constraints permit.

\begin{proof}[Proof of Theorem~\ref{power}]
By Lemmas~\ref{earlybounds} and \ref{legal4} only bounded
increases \(z\) need be considered. For \(g=2\), changing
the fourth term raises \(T\) by at least one on odd orders,
by Lemma~\ref{top}. The original fifth term there has
\(T=T_0,\ q=1/4\). This follows by substituting
\[
 (\fl{m/2}+2,\ \fl{3m/2}-4+\mu,\ \fl{m/2},\ m-1)
\]
in the fifth-term calculation of \cite[Sec.~12.4]{comp}.
The increase in the top digit costs order \(h^{-4s-1}\)
at five, more than the entire possible gain from six onward.
Thus \(z=0\).

Let \(g\geq3\). We detail the comparison to isolate the effect
of each term. A bounded increase \(z\) at four costs
\begin{equation}\label{cost4}
       zs(2g)^{s+1} h^{-3s-3}(1+O(1/h)).
\end{equation}
Write \(l=T-T_0\), bounded by Lemmas~\ref{branches}
and \ref{earlybounds}. When the fourth terms differ by
\(O(1)\), a reduction by \(C\) in \(2l+4q\) gives the
following gain at five:
\begin{equation}\label{saving5}
       Cs(4g)^s h^{-4s-1}+O(h^{-4s-2}).
\end{equation}
Indeed \(x_5=T_0F+(l/2+q)h^3/g+O(h^2)\).
The sixth term contributes
\begin{equation}\label{saving6}
       (4g)^s t^{-s}h^{-5s}+O(h^{-5s-1}).
\end{equation}
The remaining tail is \(O(h^{-6s})\).
All three error terms after \eqref{cost4} are
\(o(h^{-3s-3})\) when \(s\) stays above one by a fixed amount.
These estimates hold also for the polynomial competitors in
Lemma~\ref{try}.

At odd orders outside \(\mathcal A_g\) the unaltered
greedy continuation has \(l=0,q=q_o,t=t_o\), by \cite[Secs.~12 and 13]{comp}. A bounded positive increase cannot
improve \(2l+4q\), by Lemma~\ref{top} and \eqref{types}.
An increase in this quantity costs more than any benefit at
six, since \(4s+1<5s\). At equality a type I continuation has
\(t\geq t_o\) by Lemma~\ref{try}. Type II can tie at five
only when \(q_o=1/4\). For \(g=4,8\), Lemma~\ref{envelope}
then gives \(t\geq t_e\geq t_o\). Hence none of these
changes recovers the cost at four. Even orders have already
been settled by Lemma~\ref{legal4}.

On \(\mathcal A_g\) the choice \(z=1\) attains
\(l=0,q=q_o,t=t_o\), so the same reasoning rules out
every bounded \(z>1\). At \(z=0\) the best possible
\(2l+4q\) exceeds the one for \(z=1\) by
\[
     C_g=\begin{cases}
             2,&g=3,\\
             4(q_e-q_o),&g\geq4.
          \end{cases}
\]
For \(g=3\), \(T=T_0\) is impossible since \(q_e=1/2\)
lies beyond II. The original greedy row has \(T=T_0+1\),
\(q=1/6\), as in \cite[Sec.~12.4]{comp}. For \(g\geq4\) apply
Lemma~\ref{top} and the exceptional greedy row in \cite{comp}.

When \(C_g>0\), the ratio of the saving at five to the cost
of one at four is asymptotic to
\begin{equation}\label{ratio}
                  \frac{2^{s-1} C_g}{g}\,h^{2-s}.
\end{equation}
The later terms have smaller order than the saving.
At \(s=2\) the ratio tends to \(4/3\) for \(g=3\)
and to less than one otherwise. This proves the corresponding
rows of the theorem.

When \(C_g=0\), the entries \(g=4,8\) remain. At \(z=0\)
equality at five forces II, with \(t\geq t_e\) attained by
the greedy rule. At \(z=1\) the least possible height for the
same leading comparison at five is \(t_o\). At \(g=8\)
the two heights coincide, so \eqref{cost4} decides for zero.
At \(g=4\) they are \(1/3\) and \(3/8\) for the new and old
choices, respectively. Now the ratio of the saving at six
to the cost at four is asymptotic to
\begin{equation}\label{ratio4}
               D(s)h^{3-2s},\qquad
        D(s)=\frac{2^s}{8s}\bigl(3^s-(8/3)^s\bigr).
\end{equation}
At \(s=3/2\) we have \(D(s)<1\).
This proves the remaining row.
\end{proof}

\begin{corollary}\label{scale}
On \(\mathcal A_g\) for \(g=3\) or \(g\geq5,\ g\ne8\),
take \(s=2+\lambda/\log h\). Put
\(\lambda_g=\log(2 C_g/g)\).
Then every maximizer has \(x_4=F+1\) for
\(\lambda<\lambda_g\) and \(x_4=F\) for
\(\lambda>\lambda_g\). At equality the increase is one
exactly for \(g=3\).

For \(g=4\) put \(s=3/2+\lambda/\log h\) and
\(\lambda_4=\tfrac12\log D(3/2)\).
The increase is one for \(\lambda<\lambda_4\) and zero
otherwise. All assertions hold for sufficiently large orders
with the indicated fixed \(\lambda\).
\end{corollary}

\begin{proof}
The expansions are uniform near the indicated powers.
At equality the main ratio in \eqref{ratio} is \(2^{s-2}\).
Its distance from one is of order \(1/\log h\), larger
than the errors, and its sign relative to one is the sign
of \(\lambda_g\). In \eqref{ratio4} the ratio becomes
\(D(s)/D(3/2)\). Here \(\lambda_4<0\) and
\(D'(3/2)>0\), giving the last assertion.
\end{proof}

\section{The reciprocal sum}\label{one}

\begin{proof}[Proof of Theorem~\ref{recip}]
We first finish the comparison at the third step. In the
case \(a=1\), \(g\) even, an increase \(b\geq1\) at three
costs \(bg^2 h^{-4}+O(h^{-5})\). The greatest possible saving
at four is \(4g h^{-4}+O(h^{-5})\) by Lemma~\ref{move3}.
The fifth term cannot improve to leading order, by the two-point
test in Lemma~\ref{earlybounds}. This rules out such a change
for \(g>4\). At \(g=2\), the choices in Lemma~\ref{move3}
attain the saving with \(b=1\) and preserve the leading fifth
term. Hence they beat \(b=0\) and every \(b\geq2\).
The only fourth term giving the saving is the indicated one.

For \(g=4\) only \(b=1\) with
\(F'=(Q-1)(W+1)+(D+1)m+1\) can tie. In this case
\[
 \frac1{W+1+\beta}-\frac1{W+\beta}
 +\frac1{F'+\beta}-\frac1{F+\beta}
                 =-112h^{-5}+O(h^{-6}).
\]
Indeed, the coefficients at \(h^{-5}\) from the two differences
are \(-64,-48\). For the fourth, use
\(F=h^3/8+O(h)\) and \(F'-F=-h^2/4+5h/4+O(1)\).
Any maximizer using \(F'\) must match the leading fifth term.
By Lemma~\ref{top} it has \(T\geq T_0\). The greedy fifth term
has \(T=T_0,q=1/4\). Thus the possible gain at five is at most
\[
       16(2+1-4/6)h^{-5}+O(h^{-6}).
\]
Here \(2\) allows for the change in \(T_0F\) and \(4/6\)
uses \(q\geq1/6\). The sixth term contributes at most
\(64h^{-5}+O(h^{-6})\) by \eqref{universal}. Even their sum
cannot cover \(112h^{-5}\). This proves all the assertions
through the third step. For even \(h\) use Lemma~\ref{legal4}.

For the rest of the proof \(x_3=W\). To compare choices at
four we subtract the common expression
\[
 \sum_{y\in\{0,1,m,W,F\}}\frac1{y+\beta}
                      +\frac1{T_0 F+\beta}
\]
from the full objective and multiply by \(h^5/(4g)\).
By \eqref{tail}, \eqref{saving5} and \eqref{saving6} the
result is
\begin{equation}\label{score}
               G-2l-\theta+O(1/h),
 \qquad l=T-T_0,\quad \theta=\lim z/m .
\end{equation}
This remains valid for \(z=O(h)\) since \(Tz=O(h^2)\)
in \(x_5\). The loss at four is \(4g^2z/h^6+O(h^{-6})\)
before scaling. We compare limiting scores on fixed branches.
A strict advantage excludes a branch from every maximizer
for large \(h\), since there are only finitely many formulas
by Lemma~\ref{branches}. In particular the comparisons include
all possible tails.

Write \(G_o=1/t_o-4q_o\). On \(\mathcal B_g\), increasing
the fourth term by \(m\) gives score \(G_o+1\)
by Lemma~\ref{try}. Either other choice has \(l\geq0\).
For \(l\geq1\) its score is at most \(4/3\).
At \(l=0\) we have \(q\geq q_o\) by Lemma~\ref{top}
and \eqref{types}. The score is at most \(4-4q_o\),
strictly below \(G_o+1\) because \(t_o<1/3\) at odd
\(g\geq5\). For \(g=3\), equality would require \(q=1/6\)
and \(t=1/4\). But this is type I with \(\gamma=0\), where
\(t\geq t_o=1/3\). Thus every maximizer takes \(z=m\).

Next take \(h\in\mathcal A_g,\ g\geq3\).
The increase by one gives score \(G_o\).
Any continuation of the original fourth term with \(l\geq1\)
scores at most \(4/3\). At \(l=0\) we must have II and
\(q\geq q_e\). For \(g=3\) this is impossible.
For \(g\geq9,\ g\ne14\), the table in Section~\ref{attain}
gives \(G_o\geq38/15>17/7\). To check the minimum, within
each residue class modulo 12 both \(1/t_o\) and \(-q_o\)
are nondecreasing apart from the replacement at 14.
Checking \(9\leq g\leq20\) and \(g=26\) suffices.
At \(g=14\) we have \(G_o=216/91>33/14\).
For the remaining strict comparisons the bounds are
\[
\begin{array}{c|cccc}
 g &4&5&6&7\\ \hline
 G_o&2&38/15&10/3&142/63\\
 \text{upper bound at }z=0,\ l=0
      &39/20&17/7&17/7&29/14 .
\end{array}
\]
These are exactly the bounds from Lemma~\ref{envelope},
using \(q_e=5/14\) for \(g=7\).

At \(g=8\) the two greedy heights coincide and \(G_o=11/5\).
For \(a=1\) use \eqref{eighttrial} instead. Its score is
at least
\[
              48/13-4/6-2/3=92/39>11/5 .
\]
Lemma~\ref{envelope} again excludes every continuation of
the original fourth term. We have left \(g=8,a=3\) aside.

In fact at \(g=8,a=1\) a bounded positive increase also fails.
Only \(l=0\) could reach \(92/39\). In type I,
Lemma~\ref{top} forces \(p=q=1/4\) and \(\gamma=0\).
Lemma~\ref{try} then gives \(t\geq5/16\), hence \(G\leq11/5\).
In type II we have \(v=0\) and \(A'>a=1\).
The outer and inner estimates following \eqref{cost} exclude
\(\sigma=0\), exactly as for \(g=2\). Since \(J+H\) lies
between zero and \(2m-2\), this leaves \(\sigma=-1\).
In fact \eqref{cost} gives \(J+H=2m-3\), so \(J/m\to1\).
Dividing \(U-1+R=\alpha m+J\) by \(m\) shows that
\(8q\) is an integer. The last two
bounds for \(g=8\) in the proof of Lemma~\ref{envelope}
cover both \(q=1/4\) and \(3/8\) for every phase. Again
\(G\leq11/5\). By Lemma~\ref{branches}, an unbounded
increase of size \(O(h)\) with no bounded branch must be at
least a positive constant times \(h\).

For comparison, at multiples of six the trial \(z=1\)
attains \(G_o=10/3\) on \(a=1\). By \eqref{universal}
no larger score is possible. Thus \eqref{score} forces
\(\theta=0\) for every maximizer, which makes \(z\)
bounded by Lemma~\ref{branches}.

It remains to rule out \(z=m\) when we asserted an exact
increase of one. On \(\mathcal A_g\) this choice has
\(l\geq0\). For even \(g\geq6,\ g\ne8\) the bound
\(10/3-1=7/3\) from \eqref{universal} is strictly below
\(G_o\). For odd \(g\), if \(l=0\) then \(q\geq q_o\)
by Lemma~\ref{top}, so the score is at most \(3-4q_o\).
This loses by \(1/t_o-3\) at \(g\geq5\).
At \(g=3\) use the preceding strict argument at \(q=1/6\).
A larger \(l\) always loses.

At \(g=4\), only type I at \(l=0\) could matter, since
\(17/7-1<2\). Both triples from the proof of
Lemma~\ref{top} have two old strings with identical starting
fractions. If \(4p>1\), each of these two strings supplies
two points, and the last supplies at least one whatever
its initial fraction. This is impossible. Similarly \(4q\leq1\).
Thus \(p=q=1/4\), and the strict inequality following
Lemma~\ref{envelope} gives \(G-1<2\).
This proves the theorem.
\end{proof}

\begin{example}
To recover \eqref{gain}, compare the greedy sequence with
the greedy continuation after the unit change at \(g\)
divisible by six, \(a=3\). For \(g\geq12\) the construction
in Lemma~\ref{try} already gives that continuation. For
\(g=6\) its fifth trial also forces the least legal fifth term
to have \(T=T_0\), \(q=1/6\) and \(\gamma=0\), by
Lemma~\ref{top}. The same boundary test gives \(t_o=1/4\).
The gain in the units of \eqref{score} is
\[
        4(1/4-1/6)+4-24/7=1/3+4/7=19/21 ,
\]
as claimed. The first fraction comes from a lower digit at
five. The second comes from a change of height at six.
\end{example}

\section{Further questions}

There are two different ways the early greedy choice can fail.
In \(\mathcal A_g\) the top digit at five is usually unchanged.
A shift in the count of ones makes a different pair of lower
digits possible. In \(\mathcal B_g\) a single place is missing
in one of the two budgets in \eqref{ipair}. The entire top
digit can then decrease. The same integer budgets that govern
oscillation of the greedy sequence thus also govern comparisons
between competing prefixes.

For \(s=1\), which of the remaining odd orders force a change
at four? At \(g=8,a=3\) even the first joint score of the
two natural choices agrees. A comparison on the next scale
must take the seventh term into account. It would also be
useful to know how often the first change at four is larger
than one when \(g\) is even and \(a=1\). The contrast between \(g=6\)
and \(g=8\) shows that even its order of magnitude can change. Finally, the argument
uses the freedom to admit several representations throughout.
The corresponding problem at \(g=1\) requires a different
comparison.

\section{Verification and acknowledgment}

The \href{https://doi.org/10.5281/zenodo.25441068}{verification
archive (Zenodo 25441068)} contains the four programs for this paper.

The finite checks in Sections~\ref{small} and \ref{cover}
use the accompanying programs \texttt{trials.py} and
\texttt{cover.py}. A second enumeration in \texttt{audit.py}
checks the fifth terms by translating all four minima. The program
\texttt{edges.py} checks the polytope cuts by integer rank.
The results from \cite{comp} have their own
verification files.

OpenAI Codex assisted with the arguments, computations, code and
writing. The author directed the research, reviewed the code and
takes responsibility for the manuscript.

\bigskip
\noindent
2020 Mathematics Subject Classification: Primary 11B13, Secondary 11B75.

\noindent
Keywords: \(B_h[g]\) set, greedy sequence, reciprocal sum, Sidon set.

\medskip
\noindent
(Concerned with sequences \seqnum{A005282} and \seqnum{A365515}.)
\end{document}